\documentclass[12pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsfonts}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage[margin=1.3in]{geometry}
\usepackage{graphicx}
\usepackage{tikz}
\tikzstyle{vertex}=[circle,draw=black,fill=black,inner sep=0,minimum size=3pt,text=white,font=\footnotesize]

\newtheorem{theorem}{Theorem}
\newtheorem*{conjecture*}{Conjecture}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}

\newtheorem{definition}[proposition]{Definition}
\theoremstyle{remark}

\newtheorem*{remark*}{Remark}

\newcommand{\vs}{\vspace{3mm}}

\newcommand{\hs}{\hspace{1mm}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\N}{\mathbb{N}}

\newcommand{\lam}{\lambda}
\newcommand{\sub}{\subseteq}

\newcommand{\wt}{\widetilde}

\newcommand{\proj}{\text{proj}}

\newcommand{\uls}[2]{\underline{#2}\raisebox{-1ex}{$\scriptstyle #1$}}

\title{Separating words with $\widetilde{O}(n^{2/7})$ states: \\ an exposition}
\author{Zachary Chase}
\date{December 31, 2026}

\begin{document}

\begin{abstract}
Recently GPT 6.2 Astra proved that for any distinct $x,y \in \{0,1\}^n$, there is a deterministic finite automaton with $\widetilde{O}(n^{2/7})$ states that accepts $x$ but not $y$. We give an exposition of this proof.
\end{abstract}

\maketitle

\section{Introduction}

The \textit{separating words problem} asks for the minimum $f(n)$ such that for any distinct $x,y \in \{0,1\}^n$, there is a deterministic finite automaton with $f(n)$ states that accepts $x$ but not $y$. As of the (exact) time of writing, the best known bounds are
$$\exp( \log^{1/4-o(1)} n) \le f(n) \le n^{1/4+o(1)},$$
both due to ChatGPT (\cite{sw_14}, \cite{sw_superpolylog}). We give an exposition of the slightly worse bound 
$$f(n) \le n^{2/7+o(1)}$$
but whose proof is simpler. This still improves upon $f(n) \le n^{1/3+o(1)}$, from \cite{swtr}.

\vs

\section{Notation}

We write $[n] := \{1,\dots,n\}$ and use $\N := \{1,2,\dots\}$. 

\vs

We say a set $A \sub [n]$ is \textit{$H$-separated} if $|a-a'| \ge H$ for any distinct $a,a' \in A$.

\vs

Let $T_d = T_d(x) \in \R[x]$ be the $d^{\text{th}}$ Chebyshev polynomial. All we will need is that $T_d$ is a polynomial of degree $d$ such that $T_d(1+y) \ge 1+d^2y$ for $y \ge 0$ and $|T_d(x)| \le 1$ for $|x| \le 1$. 

\vs

A DFA is a deterministic finite automaton. We $1$-index strings.

\vs

For a string of positive integers $a_1\dots a_s$ and a modulus $m$, we write $\uls{m}{a_1\dots a_s}$ to denote the string of residues $(a_1 \text{ mod } m) \dots (a_s \text{ mod } m)$. 

\vs

For a string $S$ and an alphabet $\Delta$ (of letters), define $\proj_\Delta(S)$ to be the subsequence of $S$ consisting of the letters of $\Delta$. We define $\rho_{S;\Delta} : [|\proj_\Delta(S)|] \to [|S|]$ such that position $\rho_{S;\Delta}(i)$ maps to position $i$. For example, if $S = 0211020$ and $\Delta = \{0,1\}$, then $\proj_\Delta(S) = 01100$ and $\rho_{S;\Delta}: [5] \to [7]$ maps $\rho_{S;\Delta}(1) = 1, \rho_{S;\Delta}(2) = 3, \rho_{S;\Delta}(3) = 4, \rho_{S;\Delta}(4) = 5$, and $\rho_{S;\Delta}(5) = 7$. 

\vs

We shall use (twice) a lemma of Robson. A string $w$ is \textit{aperiodic} if, for any string $x$, the starting positions of occurrences of $w$ as a contiguous substring in $x$ are at least $\lfloor |w|/2 \rfloor$ apart. The lemma states that given any finite string $w$ over any alphabet and any distinct letters $a$ and $b$, at least one of $wa$ or $wb$ is aperiodic.

\vs

\section{Two sources of $\log$}

In this section, we prove two lemmas that give rise to only logarithms.

\begin{lemma}\label{pnmid}
Let $k \in \Z\setminus\{0\}$ be a nonzero integer. Then there is a prime $p = O(1 + \log |k|)$ that does not divide $k$.
\end{lemma}
\begin{proof}
Suppose every prime $p \le R$ divided $k$. Then $\prod_{p \le R} p \mid k$, and so $e^{(1-o(1))R} = \prod_{p \le R} p \le |k|$. The lemma follows.
\end{proof}

\vspace{1.5mm}

The next (nontrivial!) lemma is absolutely crucial to the improvement. 

\begin{lemma}\label{log_many_tests}
Let $n \in \N$. Let $t \in \N$ and $A_1,\dots,A_t \sub [n]$. Let $w : [n] \to \R$ be a function, extended to subsets by $w(A) := \sum_{x \in A} w(x)$. Suppose $w(\cap_{j=1}^t A_j) \ne 0$. Then there are $k = O(\log n)$ and $1 \le j_1 < \dots < j_k \le t$ such that $w(\cap_{i=1}^k A_{j_i}) \ne 0$.
\end{lemma}

\begin{proof}
Let $k \in \N$ be minimal s.t. there are $j_1 < \dots < j_k$ with $w(\cap_{i=1}^k A_{j_i}) \ne 0$; such a $k$ exists because we can take $k = t$. Fix such $j_1 < \dots < j_k$; by relabeling if needed, assume $j_i = i$. We will prove $k = O(\log n)$. In fact we prove $2^k - 1 \le n$. Indeed, defining 
$$B_J := \Bigl(\bigcap_{j \in J} A_j \Bigr) \cap \Bigl(\bigcap_{j \in [k]\setminus J} A_j^c \Bigr)$$
for nonempty $J \sub [k]$, it suffices to show each $B_J$ is nonempty, as they are all disjoint (and are subsets of $[n]$). To do this, note that by the principle of inclusion-exclusion,
$$w(B_J) = \sum_{J \sub I \sub [k]} (-1)^{|I\setminus J|} w\Bigl(\bigcap_{i \in I} A_i\Bigr) = (-1)^{|[k]\setminus J|} w\Bigl(\bigcap_{i \in [k]} A_i\Bigr) \ne 0,$$
where the middle equality used minimality of $k$.
\end{proof}

\begin{remark*}
The $\log n$ in Lemma \ref{log_many_tests} is tight. Indeed, let $n$ be of the form $2^k-1$ and view $[n]$ as the strings in $\{-1,+1\}^k$ that contain at least one $+1$; let $w(x) = \prod_i x_i$, and let $A_j$ be the strings with a $+1$ at index $j$.
\end{remark*}

\begin{remark*}
Consider the sets $A_j$ as ``tests" that certain $x$'s in $[n]$ can pass or not ($x$ ``passes" if $x \in A_j$). Say we have a partition $[n] = X \sqcup Y$ and the weight function is $w = 1_X - 1_Y$. Then the hypothesis of Lemma \ref{log_many_tests} says that the number of elements of $X$ that pass all the tests is different from that for $Y$. The conclusion then says we can keep only logarithmically many tests and still have that guarantee (which is a guarantee of ``separating" $X$ from $Y$). This is the way the lemma will be used.
\end{remark*}

\vs

\section{Separated sets having a different small moment}

Let $n \in \N$ and $A,B \sub [n]$ be distinct. It is classical that $A$ and $B$ have a different $m^{\text{th}}$ moment for some (non-negative integer) $m = O(n^{1/2})$. One proof of this, up to a logarithm, goes via Chebyshev polynomials.

\vs

In \cite{swtr}, we obtained a stronger bound under the assumption that $A$ and $B$ are each well-separated. Our proof, inspired by \cite{bek}, went via complex analysis. However, a more direct proof using Chebyshev polynomials is available, simply by multiplying by a linear factor to kill a nearby term (see below). This was first observed and communicated to the author (in an incredibly nonchalant manner) by Fedor Nazarov \cite{fedja} and was recently discovered by AI \cite{simpler_13}.

\begin{theorem}\label{diff_moment_sep}
Let $n$ and $H$ be positive integers with $H \le n$. Let $A,B \sub [n]$ be distinct sets that are each $H$-separated. Then there is some non-negative integer $m = O\bigl(\sqrt{\frac{n}{H}}\log n\bigr)$ such that
$$\sum_{a \in A} a^m \ne \sum_{b \in B} b^m.$$
\end{theorem}

\begin{proof}
Choose minimal $d,\lam \in \N$ such that $d^2 \ge n/H$ and $2^\lam > (n+1)^2$. Note $d\lam + 1 = O(\sqrt{\frac{n}{H}}\log n)$, so it suffices to construct a polynomial $P \in \R[x]$ of degree at most $d\lam+1$ such that 
\begin{equation}\label{P_ne}
\sum_{a \in A} P(a) \ne \sum_{b \in B} P(b).
\end{equation}
Without loss of generality we may assume $A$ and $B$ are disjoint and that $a^* := \min(A \cup B)$ lies in $A$. There is at most one element of $B$ in $(a^*,a^*+H)$; let $b^*$ denote that element if it exists and $b^* := a^*+1$ otherwise. We choose\footnote{We are raising $T_d$, not the input, to the power $\lam$.} 
$$P(x) := (x-b^*) T_d\biggl(1+\frac{H-2(x-a^*)}{n}\biggr)^\lam,$$
which indeed has degree $d\lam+1$, and prove
$$|P(a^*)| > \sum_{a \in A\setminus\{a^*\}} |P(a)| + \sum_{b \in B} |P(b)|,$$
which clearly implies \eqref{P_ne}. First note that
$$|P(a^*)| = |a^*-b^*| |T_d(1+H/n)|^\lam \ge |T_d(1+H/n)|^\lam \ge (1+d^2H/n)^\lam \ge 2^\lam$$
whilst for all $x \in [a^*+H,n]$, since $1+\frac{H-2(x-a^*)}{n} \in [-1,+1]$, one has
$$|P(x)| \le |x-b^*| \le n+1.$$
Since $P(b^*) = 0$ and there are no elements of $A$ in $(a^*, a^*+H)$, we obtain the desired
\[
|P(a^*)| \ge 2^\lam > (n+1)^2
\ge \sum_{a \in A\setminus\{a^*\}} |P(a)|
+ \sum_{b \in B} |P(b)|. \qedhere
\]
\end{proof}


\section{The needed input}\label{needed_input}

In this section, we isolate the needed data and properties to separate the two given strings. In the next section, we obtain the data along with proofs of the properties.

\vs

Let $x,y \in \{0,1\}^n$ be distinct. The following is, of course, based on $x$ and $y$.

\vs

First, we have an (aperiodic) string $w$ of length $O(n^{2/7})$. 

\vs

Second, we have a modulus of the form $pq$ where $pq = \wt{O}(n^{2/7})$, an ``alphabet" $\Omega \sub \Z/pq\Z$ of size $|\Omega| = O(\log n)$, and a word $U$ with letters in $\Omega$ of size $|U| = O(\log^2 n)$.

\vs

Third, we have $L' = O(\log n)$ and for each $1 \le i \le L'$, a prime $q_i' = O(\log n)$, an associated residue $r_i'$ mod $q_i'$, and a pair $d_{2i-1},d_{2i}$ of positive integers. The $d_j$'s satisfy $1 \le d_1 < d_2 \le d_3 < d_4 \le \dots \le d_{2L'-1} < d_{2L'} \le |U|$. 

\vs

Let $\wt{\tau}^x_1 < \wt{\tau}^x_2 < \dots$ be the times whose residue mod $pq$ is in $\Omega$ and at which [an appearance of $w$ as a contiguous substring in $x$] ends. 

\vs

The guarantee on which we (can) build our DFA is that
$$\#\{j : \uls{pq}{\wt{\tau}^x_j \dots \wt{\tau}^x_{j+|U|-1}} = U \text{ and } \wt{\tau}^x_{j+d_{2i}-1} - \wt{\tau}^x_{j+d_{2i-1}-1} \equiv r_i' \text{ mod } q_i' \hs \hs \forall 1 \le i \le L'\}$$
is different from that for $y$.

\vs

\section{The choices and proofs}

Fix distinct $x,y \in \{0,1\}^n$. 

\vs

Set $\ell := \lfloor n^{1/7} \rfloor$ and $L := \lceil \log n\rceil$. We assume $n$ is sufficiently large. 

\vs

Note that, for a string $z$, if $zx$ and $zy$ can be separated by a DFA with $m$ states, then $x$ and $y$ can be separated by a DFA with $m$ states. Thus, we can prepend $x$ and $y$ by a common string of length $o(n)$ without loss of generality. Similarly, we may append by a common small string. We use these observations thrice below.

\vs

\subsection{The lists}

\text{}

\vs

Let $t^*$ be minimal such that $x_{t^*} \ne y_{t^*}$. We may assume $t^* \ge 2\ell^2$ by prepending $x$ and $y$ by, say, $0^{2\ell^2}$.

\vs

Let $w$ be a string of length $2\ell^2$ such that $w$ is aperiodic and is either $x_{t^*-2\ell^2+1}\dots x_{t^*}$ or $y_{t^*-2\ell^2+1}\dots y_{t^*}$; without loss of generality, $w = x_{t^*-2\ell^2+1}\dots x_{t^*}$. 

\vs

Let $\tau^x_1 < \tau^x_2 < \dots$ be the times\footnote{We call indices in $x$ or $y$ \textit{times}.} at which [an occurrence of $w$ as a contiguous substring in $x$] ends. The set of these $\tau^x$'s is\footnote{This is $\ell$ raised to the power two.} $\ell^2$-separated. Similarly define $\tau^y_1 < \tau^y_2 < \dots$, the set of which is also $\ell^2$-separated. 

\vs

We call $\{\tau^x_1,\tau^x_2,\dots\}$ and $\{\tau^y_1,\tau^y_2,\dots\}$ \textit{lists} and use the term \textit{index} for them (as opposed to \textit{time} for indices of $x$ and $y$). The two lists are of course not equal, as $t^*$ is in $x$'s list but not $y$'s.

\vs

We may assume $y$'s list is not a proper prefix of $x$'s by appending $w$ to both strings. Thus, there is a minimal index $j^*$ at which the two lists disagree. We may also assume $j^* \ge 2\ell$, by prepending $w^{2\ell}$ to both strings.  

\vs

The author finds it psychologically helpful to now forget how these lists arose and pretend they are arbitrary lists of separated positive integers (in increasing order, such that they first differ at an index $j^* \ge 2\ell$).

\vs

\subsection{The gap tests and the modulus $pq$}

\text{}

\vs

We reiterate $j^*$ is minimal such that $\tau^x_{j^*} \ne \tau^y_{j^*}$, and $j^* \ge 2\ell$. Choose a prime $q = O(\log n)$ such that $\tau^x_{j^*} \not \equiv \tau^y_{j^*} \text{ mod } q$. Let $Q$ be a string, over the alphabet $\Z/q\Z$, of length $2\ell$ such that $Q$ is aperiodic and is either $\uls{q}{\tau^x_{j^*-2\ell+1}\dots\tau^x_{j^*}}$ or $\uls{q}{\tau^y_{j^*-2\ell+1}\dots\tau^y_{j^*}}$.

\vs

Let $t_1 < \dots < t_{2\ell}$ be the times that $Q$ corresponds to (either $\tau^x_{j^*-2\ell+1} < \dots < \tau^x_{j^*}$ or $\tau^y_{j^*-2\ell+1} < \dots < \tau^y_{j^*}$). For each $1 \le i \le 2\ell-1$, let $q_i$ be a prime at most $100 \log n$. We say that a block $\tau^z_j\dots \tau^z_{j+2\ell-1}$ \textit{passes the $i^{\text{th}}$ gap test} if 
$$\tau^z_{j+i} - \tau^z_{j+i-1} \equiv t_{i+1} - t_i \mod q_i,$$
where $1 \le i \le 2\ell-1$ and $z \in \{x,y\}$. We choose the $q_i$'s as follows.

\vspace{1.5mm}

\begin{lemma}\label{qis_prop}
There is a choice of primes $q_1,\dots,q_{2\ell-1} \le 100\log n$ so that for any block $\tau^z_j\dots \tau^z_{j+2\ell-1}$ (in $x$ or $y$) that passes all the gap tests, there are at most $3L-1$ many $i \in \{1,\dots,2\ell-1\}$ for which
$$\tau^z_{j+i}-\tau^z_{j+i-1} \ne t_{i+1}-t_i.$$
\end{lemma}

\begin{proof}
We choose each $q_i$ uniformly at random from the primes at most $100 \log n$, with the choices across $i$ being independent. We show the expected number of [blocks that pass all the gap tests but for which there are at least $3L$ many ``bad" $i$'s] is strictly less than $1$, which gives the conclusion. Indeed, there are (crudely) at most $2n$ blocks of length $2\ell$ in total and for any fixed one that has at least $3L$ many ``bad" $i$'s, the probability it passes all the gap tests is at most $(1/50)^{3L} < \frac{1}{2n}$, since for any fixed $i$ and $j$, if $\tau^z_{j+i}-\tau^z_{j+i-1} \ne t_{i+1}-t_i$, then the probability $\tau^z_{j+i} - \tau^z_{j+i-1} \equiv t_{i+1} - t_i \text{ mod } q_i$ is at most $1/50$. 
\end{proof}

\vspace{1.5mm}

Let
$$A := \{\tau^x_j : \uls{q}{\tau^x_j \dots \tau^x_{j+2\ell-1}} = Q \text{ and } \tau^x_j \dots \tau^x_{j+2\ell-1} \text{ passes all the gap tests}\}$$
and $B$ be defined analogously for $y$. As (by the definition of $Q$ and the $t_i$'s) exactly one set includes $\tau^x_{j^*-2\ell+1} (= \tau^y_{j^*-2\ell+1}$), we have that $A \ne B$. 

\vs

Furthermore, the sets $A$ and $B$ are each $\ell^3$-separated: indeed, since $Q$ is aperiodic, $A$ is an $\ell$-separated ``sublist" of $\{\tau^x_1, \tau^x_2,\dots\}$ which was itself an $\ell^2$-separated set.

\vs

Therefore, by Theorem \ref{diff_moment_sep}, there is some non-negative integer $m = O(\sqrt{\frac{n}{\ell^3}}\log n) = O(n^{2/7} \log n)$ such that 
$$\sum_{a \in A} a^m \ne \sum_{b \in B} b^m.$$
Therefore, we may choose a prime $p = O(n^{2/7}\log^2 n)$ such that
$$p \nmid \Bigl(\sum_{a \in A} a^m - \sum_{b \in B} b^m\Bigr) \hs \hs \hs \hs \text{and} \hs \hs \hs \hs p \nmid \prod_{1 \le i < j \le 2\ell} (t_j-t_i);$$
indeed, each is a nonzero number of size $\exp(O(n^{2/7} \log^2 n))$, so Lemma \ref{pnmid} applied to their product gives the desired $p$.

\vs

That $p \nmid \sum_{a \in A} a^m - \sum_{b \in B} b^m$ implies there is some residue $r_p$ mod $p$ for which 
\begin{equation}\label{ne_modp}
\#\{a \in A : a \equiv r_p \text{ mod } p\} \not \equiv \#\{b \in B : b \equiv r_p \text{ mod } p\} \mod p;
\end{equation}
indeed, otherwise $\sum_{a \in A} a^m \equiv \sum_{b \in B} b^m \mod p$ would follow from splitting the sums based on residues modulo $p$.

\vs

All we will use from \eqref{ne_modp} is that the two counts are not equal. That is,
\begin{equation}\label{Q_and_r_p}
\#\{\tau^x_j \equiv r_p \text{ mod } p : \uls{q}{\tau^x_j \dots \tau^x_{j+2\ell-1}} = Q \text{ and } \tau^x_j \dots \tau^x_{j+2\ell-1} \text{ passes all the gap tests}\}
\end{equation}
is different from that for $y$. It follows that there is some string $V$ with letters in $\Z/pq\Z$ so that
\begin{equation}\label{V_and_all_tests}
\#\{\tau^x_j : \uls{pq}{\tau^x_j \dots \tau^x_{j+2\ell-1}} = V \text{ and } \tau^x_j \dots \tau^x_{j+2\ell-1} \text{ passes all the gap tests}\}
\end{equation}
is different from that for $y$. Indeed, summing \eqref{V_and_all_tests} over all $V$ such that [$V \text{ mod } q = Q$ and $V$'s first letter is $r_p$ mod $p$] recovers \eqref{Q_and_r_p}.

\vs

Finally, we note that $p \nmid \prod_{1 \le i < j \le 2\ell} (t_j - t_i)$ implies each letter of $V$ occurs at most $3L$ many times in $V$. Indeed, say the block $\tau^z_j \dots \tau^z_{j+2\ell-1}$ satisfies $\uls{pq}{\tau^z_j \dots \tau^z_{j+2\ell-1}} = V$ and passes all the gap tests (clearly one such block must exist); then by Lemma \ref{qis_prop}, it can be partitioned into at most $3L$ subblocks such that $\tau^z_{j+i} - \tau^z_{j+i-1} = t_{i+1}-t_i$ for all $i$ such that $i$ and $i+1$ are in the subblock; in each such subblock, each letter occurs at most once.

\vs

That each letter of $V$ occurs at most $3L$ times in $V$ is the whole reason we have the gap tests. It ensures the final word $U$ we obtain is small, of size $\text{poly}(\log n)$.

\vs

\subsection{Keeping only logarithmically many tests}

\text{}

\vs

From here on out, we use $B^z$ to denote a block (of times) of the form $\tau^z_j \dots \tau^z_{j+\ell'-1}$ where $z \in \{x,y\}$ and $\ell'$ might not be $2\ell$. Note, though, that $\uls{pq}{B^z} = V$ implies $\ell' = 2\ell$. Furthermore, we give each block in $x$ weight $+1$ and each block in $y$ weight $-1$ (if a block occurs in $x$ and $y$ it gets weight $0$). 

\vs

Now, of course \eqref{V_and_all_tests} is equal to
$$\# \bigcap_{i=1}^{2\ell-1} \{B^x : \uls{pq}{B^x} = V \text{ and } B^x \text{ passes the $i^{\text{th}}$ gap test}\}.$$
As the count for $y$ is different, the weight of the intersection
$$\bigcap_{i=1}^{2\ell-1} \{B^z : \uls{pq}{B^z} = V \text{ and } B^z \text{ passes the $i^{\text{th}}$ gap test}, z \in \{x,y\}\}$$
is, by definition, nonzero. Therefore, because there are at most $2n$ many blocks of length $2\ell$, Lemma \ref{log_many_tests} implies there exists $I \sub [2\ell-1]$ of size $|I| = O(\log n)$ such that
\begin{equation}\label{num_V_kept_gap_tests}
\begin{aligned}
& \#\bigcap_{i \in I} \{B^x : \uls{pq}{B^x} = V \text{ and } B^x \text{ passes the $i^{\text{th}}$ gap test}\} \\
& =: \#\{B^x : \uls{pq}{B^x} = V \text{ and } B^x \text{ passes the kept gap tests}\}
\end{aligned}
\end{equation}
is different from that for $y$. 

\vs

Let $\Sigma \sub \Z/pq\Z$ consist of the first and last letters of $V$ as well as, for each $i \in I$, the pair relating to the $i^{\text{th}}$ gap test, i.e., the $i^{\text{th}}$ and $(i+1)^{\text{st}}$ letters of $V$. 

\vs

Of course $|\Sigma| = O(\log n)$. 

\vs

For each $i \in I$, let $k_i \in [|\proj_\Sigma(V)|]$ be such that $\rho_{V;\Sigma}(k_i) = i$. That is, $i$ maps to location $k_i$ when projecting $V$ to $\Sigma$; note that then $i+1$ maps to $k_i+1$.

\begin{definition}\label{allowed_def}
We say that a block $B^z = \tau^z_j\dots \tau^z_{j+\ell'-1}$ is \textup{allowed} if 
\begin{enumerate}
\item the first and last letters are in $\Sigma$: $\uls{pq}{\tau^z_j}, \uls{pq}{\tau^z_{j+\ell'-1}} \in \Sigma$,

\vs

\item $\textup{\proj}_\Sigma(\uls{pq}{B^z}) = \textup{\proj}_\Sigma(V)$, and

\vs

\item with $\rho := \rho_{\uls{pq}{B^z};\Sigma}$, it holds for all $i \in I$ that
$$\tau^z_{j+\rho(k_i+1)-1} - \tau^z_{j+\rho(k_i)-1} \equiv t_{i+1}-t_i \mod q_i.$$
\end{enumerate}
\end{definition}

\vs

Condition (3) checks the $i^{\text{th}}$ gap test at the locations that map to the pair that the relevant pair in $V$ map to. See the figure below.

\vs

Condition (3) might seem a bit weird at first, as we could be checking the $i^{\text{th}}$ gap test at the ``wrong" locations. However, note that now we are beginning to consider blocks of length not just $2\ell$, so there are no ``true" locations we should be checking. 

\vs

\includegraphics[scale=0.2]{1}

\vs

The figure above is one possibility. The $v_i$'s are the letters of $V$. The letters with dots above/below them are the ones in $\Sigma$, and the brackets above pairs of $v_i$'s denote the pairs pertaining to the kept gap tests. The block with letters $u_i$ has brackets to denote which pairs we check the kept gap tests on. Note the positions of such a pair need not be consecutive in $u$. It just so happened that $v_5$ and $v_8$ are in $\Sigma$ and that $v_{11}$ is in $\Sigma$ for two reasons.

\vs

Note that if a block $B^z$ spells $V$, i.e., $\uls{pq}{B^z} = V$, then $B^z$ is allowed if and only if it passes the kept gap tests (at the ``correct" locations). Therefore, \eqref{num_V_kept_gap_tests} implies
\begin{equation}\label{allowed_V_num}
\#\{B^x : B^x \text{ is allowed and } \uls{pq}{B^x} = V\}
\end{equation}
is different from that for $y$. 

\vs

Now, a string $S$ with letters in $\Z/pq\Z$ equals $V$ if and only if\footnote{This is a classical, general fact. To construct a string $S$ from each of its projections onto one or two letters, first note that the projections onto (single) letters give the count of each letter in $S$ and thus the length of $S$. Then all projections onto two letters tell you the starting letter of $S$, allowing one to inductively keep figuring out the next letter.} for each $a,b \in \Z/pq\Z$, $\proj_{\{a,b\}}(S) = \proj_{\{a,b\}}(V)$. Therefore,
$$\{B^x : B^x \text{ is allowed and } \uls{pq}{B^x} = V\}$$
$$= \bigcap_{a,b \in \Z/pq\Z} \{B^x : B^x \text{ is allowed and } \proj_{\{a,b\}}(\uls{pq}{B^x}) = \proj_{\{a,b\}}(V)\}.$$
Because of \eqref{allowed_V_num}, Lemma \ref{log_many_tests} once again implies there are $R = O(\log n)$ and pairs of letters of $\Z/pq\Z$, $(a_1,b_1),\dots,(a_R,b_R)$, so that
\begin{equation}\label{num_allowed_and_kept_proj_tests}
\#\{B^x : B^x \text{ is allowed and } \proj_{\{a_j,b_j\}}(\uls{pq}{B^x}) = \proj_{\{a_j,b_j\}}(V) \hs \hs \hs \forall 1 \le j \le R\}
\end{equation}
is different from that for $y$.

\vs

\subsection{The word $U$, and projecting the lists}

\text{}

\vs

Let $\Omega = \Sigma \cup \bigcup_{j=1}^R \{a_j,b_j\}$. Of course, $|\Omega| = O(\log n)$. By \eqref{num_allowed_and_kept_proj_tests}, there is some word $U$ over $\Omega$ so that 
\begin{itemize}
\item There exists an allowed $B^z_0$ such that $\proj_{\{a_j,b_j\}}(\uls{pq}{B^z_0}) = \proj_{\{a_j,b_j\}}(V)$ for all $1 \le j \le R$ and $\proj_\Omega(\uls{pq}{B^z_0}) = U$, and

\vs

\item The count
\begin{equation}\label{num_allowed_and_U}
\#\{B^x : B^x \text{ is allowed and } \proj_\Omega(\uls{pq}{B^x}) = U\}
\end{equation}
differs from that for $y$.
\end{itemize}

\vspace{1.5mm}

Indeed, if $B^x$ is allowed and $\proj_\Omega(\uls{pq}{B^x}) = U$, then for any $1 \le j \le R$, we have $\proj_{\{a_j,b_j\}}(\uls{pq}{B^x}) = \proj_{\{a_j,b_j\}}(U) = \proj_{\{a_j,b_j\}}(\uls{pq}{B^z_0}) = \proj_{\{a_j,b_j\}}(V)$. 

\vspace{1.5mm}

\begin{lemma}\label{size_of_U}
The length of $U$ is small: $|U| = O(\log^2 n)$.
\end{lemma}

\begin{proof}
We claim that each letter $\omega \in \Omega$ occurs the same number of times in $U$ as it does in $V$. Indeed, first note that since $B^z_0$ is allowed, $\proj_\Sigma(U) = \proj_\Sigma(\uls{pq}{B^z_0}) = \proj_\Sigma(V)$, handling the case $\omega \in \Sigma$. And if $\omega \in \bigcup_{j=1}^R \{a_j,b_j\}$, say $\omega \in \{a_j,b_j\}$, then $\proj_{\{a_j,b_j\}}(U) = \proj_{\{a_j,b_j\}}(\uls{pq}{B^z_0}) = \proj_{\{a_j,b_j\}}(V)$ gives the claim for $\omega$.

\vs

As each letter of $V$ occurs at most $3L$ times in $V$, it follows each letter of $U$ occurs at most $3L$ times in $U$. Since $|\Omega| = O(\log n)$, the lemma follows.
\end{proof}

\vspace{1.5mm}

Let $L' = |I|$ and, writing $I = \{s_1 < \dots < s_{L'}\}$, let $q_i' = q_{s_i}$, $r_i' := t_{s_i+1}-t_{s_i} \text{ mod } q_i'$, and $d_{2i-1} = \rho_{U;\Sigma}(k_{s_i}), d_{2i} = \rho_{U;\Sigma}(k_{s_i}+1)$. The point will come very soon (i.e., \eqref{kept_gap_test_new_form}). 

\vs

Now project the two lists ($\{\tau^x_1 < \tau^x_2 < \dots\}$ and $\{\tau^y_1 < \tau^y_2 <\dots\}$) onto $\Omega$. That is, we get sublists $\{\wt{\tau}^x_1 < \wt{\tau}^x_2 < \dots\}$ and $\{\wt{\tau}^y_1 < \wt{\tau}^y_2 < \dots\}$, consisting of the times $\tau^z_j$ whose residue modulo $pq$ is in $\Omega$. We call a block $\wt{\tau}^z_j \dots \wt{\tau}^z_{j+|U|-1}$ in the projected list a \textit{projected block}.

\vs

For each $z \in \{x,y\}$, we claim that allowed blocks $B^z$ with $\proj_\Omega(\uls{pq}{B^z}) = U$ (naturally) correspond bijectively to projected blocks $\wt{B}^z = \wt{\tau}^z_j \dots \wt{\tau}^z_{j+|U|-1}$ such that 
\begin{equation}\label{kept_gap_test_new_form}
\wt{\tau}^z_{j+d_{2i}-1}-\wt{\tau}^z_{j+d_{2i-1}-1} \equiv r_i' \text{ mod } q_i'
\end{equation}
for all $1 \le i \le L'$ and such that $\uls{pq}{\wt{B}^z} = U$. 

\vs

Indeed, take any such block $B^z$ and project it onto $\Omega$ to get $\wt{B}^z$; then of course $\uls{pq}{\wt{B}^z} = U$, and, due to the second condition of Definition \ref{allowed_def}, the third condition translates to \eqref{kept_gap_test_new_form}. Condition 1 ensures this mapping is injective. To see surjectivity, fix such a projected block $\wt{B}^z$, and let $B^z$ denote the block from which it came, with endpoints in $\Sigma$; then, as one can easily check, $B^z$ is allowed.

\vs

Therefore, \eqref{num_allowed_and_U} implies the count
$$\#\{j : \uls{pq}{\wt{\tau}^x_j\dots\wt{\tau}^x_{j+|U|-1}} = U \text{ and } \wt{\tau}^x_{j+d_{2i}-1}-\wt{\tau}^x_{j+d_{2i-1}-1} \equiv r_i' \text{ mod } q_i' \hs \hs \forall 1 \le i \le L'\}$$
differs from that for $y$. This is exactly what we wanted (in Section \ref{needed_input}).

\vs

\section{Constructing the DFA}

As usual, this part of the argument does not contain any new ideas (of course, the reader should always make sure it's indeed possible to construct the needed DFA!).

\vs

Recall that our goal is to exploit the fact that
$$\#\{j : \uls{pq}{\wt{\tau}^x_j \dots \wt{\tau}^x_{j+|U|-1}} = U \text{ and } \wt{\tau}^x_{j+d_{2i}-1} - \wt{\tau}^x_{j+d_{2i-1}-1} \equiv r_i' \text{ mod } q_i' \hs \hs \forall 1 \le i \le L'\}$$
is different from that for $y$, where the $\wt{\tau}^x_j$'s are the times at which $w$ ends as a contiguous substring in $x$ and which satisfy $\wt{\tau}^x_j \text{ mod } pq \in \Omega$.

\vs

Take some residue $r$ modulo $|U|$ so that the counts for $j \equiv r \text{ mod } |U|$ are different, and then take a prime $q_0 = O(\log n)$ not dividing the (nonzero) difference of the two (restricted) counts.

\vs

Now we sketch the construction of the DFA. We start with the trivial parts.

\vs

The state space will be a product set, with one factor being $\Z/q_0\Z$, which just increments by $1$ modulo $q_0$ each time we find a desired $j \equiv r \text{ mod } |U|$. Another is $\Z/|U|\Z$, which just increments by $1$ modulo $|U|$ each $\wt{\tau}^z_j$ we encounter. Another factor is $\Z/\max_i(q_i')\Z$, which increments by $1$ modulo $q_i'$ every time step, where $i$ is such that the current residue modulo $|U|$ (tracked by the second factor) is in $[r+d_{2i-1}-1, r+d_{2i}-1)$; we reset to $0$ at $r+d_{2i}-1$ after checking whether it is $r_i'$ mod $q_i'$. Another factor is $\{\text{true},\text{false}\}$ which checks whether all the conditions we are checking are currently satisfied (i.e., it starts off as false, becomes true when $j$ is $r$ mod $|U|$, and switches to false either when the next $\wt{\tau}^z_j \text{ mod } pq$ is not the next letter of $U$ or when $\wt{\tau}^z_{j+d_{2i}-1} - \wt{\tau}^z_{j+d_{2i-1}-1} \not \equiv r_i' \text{ mod } q_i'$; it increments the first factor if it is true when we next get to $j$ that is $r-1$ mod $|U|$ and finish the checks relating to it).

\vs

The only nontrivial part (and only remaining factor to describe) is how we find all the $\wt{\tau}^z_j$'s, the issue being they could correspond to overlapping occurrences of $w$. The last factor (of the state space) will have $pq + O(\ell^2 \log n)$ many states; they are of the form $(r_{pq},k)$ where $r_{pq} \in \Z/pq\Z$ and $k \in \{0,\dots,2\ell^2\}$, such that, for each $k \ne 0$, there are only $O(\log n)$ many $r_{pq}$'s for which $(r_{pq},k)$ is an included state.

\vs

Say the DFA has currently read times $1,\dots,t$, inclusive. We call a positive integer (a \textit{length}) $j \in \{1,\dots,2\ell^2\}$ \textit{eligible} if the last $j$ bits read are a prefix of $w$ and if $t+(2\ell^2-j) \text{ mod } pq \in \Omega$. The latter condition corresponds to whether, if the last $j$ bits read are the start of an occurrence of $w$, the associated end-time (modulo $pq$) is in $\Omega$. 

\vs

Let $k_t$ denote the largest eligible length, with $k_t=0$ if there is no eligible length. The relevant factor of the state will just store $(t \text{ mod } pq, k_t)$. The point is that the pair $(t \text{ mod } pq, k_t)$ contains enough information to recover all eligible lengths, allowing us to update when reading the next bit (in case $k_t$ is no longer eligible, we can find the next largest eligible one), and to check whether an occurrence of $w$ as a contiguous substring has just ended (whether $k_t = 2\ell^2$) at a time whose residue modulo $pq$ is in $\Omega$.

\vs

And indeed, for each $k \in \{1,\dots,2\ell^2\}$, there are at most $|\Omega|$ residues mod $pq$ that could have $k$ as an eligible length. 

\vs

In total, we have 
$$q_0 \cdot |U| \cdot \Bigl(\max_i q_i'\Bigr) \cdot 2 \cdot \Bigl(pq + O(\ell^2 \log n)\Bigr) = O(n^{2/7}\log^7 n)$$
many states in our DFA.

\section{Acknowledgments}

The author is incredibly grateful to OpenAI for producing the models that led to this wonderful result and for allowing the public to use their models. Thanks to Swee Hong Chan for helpful advice and John Nicol for helpful comments.

\section{AI Disclosure}

The author wrote everything except the references (which he chose). GPT 6.3 Astra was used to help understand parts of the argument, and to generate the figure used from an uploaded sketch drawn by the author.

\end{document}